\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Only Two Closed Surfaces Cap Limit Cycles in Every Compact Analytic Family: the Sphere and the Projective Plane},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Limit cycles on closed surfaces]{Only Two Closed Surfaces Cap Limit Cycles in Every Compact Analytic Family: the Sphere and the Projective Plane}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25747250}{December 29, 2026, 09:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MXFTB.NDLSF}{mathpreprints.org/MXFTB.NDLSF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We determine the closed connected surfaces on which every compact real analytic
family of vector fields has a uniform bound on the number of limit cycles of its
members. They are exactly the sphere and the real projective plane. The bound on
the sphere is a recent result of others, which we carry over to the projective plane. On every other
closed surface we construct one real analytic family, with two parameters on a
torus, for which the number of hyperbolic limit cycles of a member is unbounded. On the Klein
bottle, for every $n\ge1$ some member without equilibria has exactly $n+1$ periodic
orbits, all hyperbolic, and exactly $n-1$ of them separate the surface. On orientable
closed surfaces this cannot happen: the limit cycles that separate the surface are
uniformly bounded in number in every compact real analytic family, even when they
are counted with multiplicity. For smooth one-parameter families on the torus we
prove, for each prescribed growth sequence, that every family in a residual subset of
a nonempty open set has members with at least the prescribed numbers of attracting and
of repelling cycles, at arbitrarily large return periods. We also give superpolynomial
lower bounds in the plane and on the cylinder, which extend results of Gerko and Lu. For every sign-changing trigonometric polynomial
$g$ and every sufficiently large $d$, depending on $g$, there are trigonometric Abel equations of degree at most
$d$, with either one of the two coefficients equal to $g$, that have more than
$d^{c\sqrt{\log\log d}}$ hyperbolic periodic solutions, where $c>0$ is an absolute
constant. The same growth holds for nested limit cycles of planar polynomial systems
with constant angular speed, and for nondegenerate critical orbits of the period
function of a polynomial global center.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/MXFTB.NDLSF}{mathpreprints.org/MXFTB.NDLSF} and \href{https://github.com/david44hello/paper_limit_cycles_closed_surfaces/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 09:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25747250}{doi:10.5281/zenodo.25747250} (latest \href{https://doi.org/10.5281/zenodo.25747249}{25747249}) \textperiodcentered{} \href{https://github.com/david44hello/paper_limit_cycles_closed_surfaces/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_limit_cycles_closed_surfaces/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A limit cycle of a vector field on a surface is a periodic orbit that is isolated
among the periodic orbits of the field. How many limit cycles can the members of a
family of vector fields have? For polynomial vector fields of degree at most $d$ in
the plane this is part of Hilbert's sixteenth problem, and a bound that depends only
on $d$ is proved in \cite{OAI}; see also the exposition \cite{Exposition}. For compact
real analytic families on the sphere there is a uniform bound by \cite{Sphere}, and
for generic smooth families on the sphere by Gulkanov \cite{Gul}, who asks what
happens on other surfaces \cite[Problem~4]{Gul}. We answer the corresponding question
for all compact real analytic families: a uniform bound exists on the sphere and on the
projective plane, and on no other closed surface. We then give lower bounds for the growth
of the number of cycles with the degree in the plane and on the cylinder.

\subsection{Which closed surfaces have a uniform bound}

Surfaces are connected, and a closed surface is compact without boundary. Periodic
orbits are nonconstant and are counted as subsets of the surface, so that a limit
cycle is counted once. A periodic orbit is \emph{hyperbolic} if its multiplier, the
derivative of the first return map of a transversal at the orbit, has absolute value
different from one. The multiplier can be negative on a nonorientable surface.
A hyperbolic periodic orbit is a limit cycle. An orbit \emph{separates} the surface
if its complement is not connected.

We say that a closed real analytic surface has the \emph{uniform finiteness property}
if for every family of tangent vector fields on it that is jointly real analytic in the
point and in a parameter from a compact real analytic manifold there is a finite number,
depending on the family, that bounds the number of limit cycles of each member. No
single bound for all families is intended.

\begin{theorem}\label{thm:surfaces}
The closed surfaces with the uniform finiteness property are precisely the sphere and
the real projective plane. On every other closed surface there is one real analytic
family of vector fields, with parameters in a two-dimensional torus, for which the number
of hyperbolic limit cycles of a member is not bounded.

On the Klein bottle the family can be chosen so that for every $n\ge1$ it has a member
without equilibria that has exactly $n+1$ periodic orbits, all of them hyperbolic.
Exactly $n-1$ of these separate the Klein bottle.
\end{theorem}

The next theorem shows that on orientable surfaces only the nonseparating cycles can
be responsible for unbounded numbers. The \emph{multiplicity} of a limit cycle of an
analytic vector field on an orientable surface is the order of vanishing, at the cycle,
of the first return map minus the identity in an analytic coordinate on a transversal.

\begin{theorem}\label{thm:separating}
Let $S$ be a closed orientable real analytic surface. For every jointly real analytic
family of vector fields on $S$ over a compact real analytic parameter manifold there is
a constant that bounds, for each member of the family, the sum of the multiplicities of
all limit cycles that separate $S$.
\end{theorem}

Every periodic orbit on the sphere separates it, so the bound on the sphere holds with
multiplicity. The same is true on the projective plane, with the multiplicity
defined in the same way by the first return map (Corollary~\ref{cor:multiplicity}).
The Klein bottle in Theorem~\ref{thm:surfaces} shows that orientability cannot be omitted.

For smooth families we consider the torus $(\mathbb R/\mathbb Z)^2$ with coordinates
$(t,x)$ and vector fields that depend on a parameter $\lambda\in[0,1]$. Let $\mathcal U$
be the set of the $C^\infty$ families, smooth jointly in $(t,x,\lambda)$, for which
$\dot t>0$ everywhere and the lifted rotation number of the return map to the circle
$t=0$ is not constant in $\lambda$; the lift is the one obtained by following the flow
for one turn in $t$. This is a nonempty open set in the $C^\infty$ topology. The
\emph{section period} of a periodic orbit is the number of its points on the circle $t=0$.

\begin{theorem}\label{thm:smooth}
Fix any sequence $M_1,M_2,\ldots$ of positive integers. There is a residual subset of
$\mathcal U$ such that for each family in it and each parameter interval on which the
lifted rotation number is not constant the following holds. For arbitrarily large $q$
some member with parameter in this interval has at least $M_q$ attracting and at least
$M_q$ repelling hyperbolic periodic orbits of section period $q$.
\end{theorem}

\subsection{Lower bounds in terms of the degree}

For polynomial systems in the plane the number of limit cycles is bounded in terms of
the degree. For scalar equations that are polynomial in the state and have trigonometric
coefficients, the number of isolated periodic solutions is bounded in terms of the two
degrees. We give lower bounds that grow faster than every fixed power of the degree. Let $\mathcal T_d$ be the
space of real trigonometric polynomials of degree at most $d$ on the circle of length
$2\pi$. An Abel equation
\begin{equation}\label{eq:triglower-abel}
 x'=A(t)x^3+B(t)x^2
\end{equation}
with trigonometric coefficients is a vector field on the cylinder, with $t'=1$. Its
periodic solutions, which are the finite real solutions with $x(0)=x(2\pi)$, are the
periodic orbits of this field. Such a solution is hyperbolic if the derivative of the
return map at it differs from one.

\begin{theorem}\label{thm:abel}
There is an absolute constant $c>0$ with the following property. Fix a real
trigonometric polynomial $g$ taking both signs. For every sufficiently large $d$,
depending on $g$, each of the two families
\[
 A=g,\quad B\in\mathcal T_d
 \qquad\text{and}\qquad
 B=g,\quad A\in\mathcal T_d
\]
contains an equation \eqref{eq:triglower-abel} having more than $d^{c\sqrt{\log\log d}}$
distinct positive hyperbolic periodic solutions. In the first family $B$ can have mean
zero. In the second the equation can be chosen to have, in addition, a hyperbolic solution
$1/P$ that is larger than all of these solutions, where $P$ is a strictly positive
trigonometric polynomial.
\end{theorem}

A planar polynomial system is called \emph{rigid} if it has the form
\begin{equation}\label{eq:rigid}
  \dot X=-Y+XR(X,Y),\qquad \dot Y=X+YR(X,Y)
\end{equation}
with a polynomial $R$. Its angular speed off the origin is one. Let $H_{\rm rig}(D)$ be
the supremum of the numbers of limit cycles of rigid systems of degree at most $D$, with
the degree taken after the multiplication by $X$ and $Y$.

\begin{theorem}\label{thm:thin}
Let $n,d\ge0$ be integers. For the equation
\begin{equation}\label{eq:scalar}
  u'=f(t,u)=\sum_{j=0}^n a_j(t)u^j,\qquad u(0)=u(2\pi),
\end{equation}
with real trigonometric coefficients of degree at most $d$, the number of distinct
finite real solutions that are isolated among all such solutions is at most $H_{\rm rig}(d+2n+1)$. More precisely, for any
finite selection of $N$ such solutions and any open annulus about the unit circle, one
rigid system of that degree or less has at least $N$ nested hyperbolic limit cycles in
the annulus, each of minimal period $2\pi$.
\end{theorem}

\begin{corollary}\label{cor:rigid}
There is an absolute constant $c>0$ such that for every sufficiently large $D$ some rigid
system of degree at most $D$ has more than $D^{c\sqrt{\log\log D}}$ nested hyperbolic
limit cycles, all of minimal period $2\pi$. In particular
$H_{\rm rig}(D)>D^{c\sqrt{\log\log D}}$.
\end{corollary}

Within the period annulus of a center there are no limit cycles, and one counts the critical points of the
period instead. A \emph{global center} is an equilibrium such that every other orbit in
the plane is periodic. The period of an orbit is its least positive period. An orbit is
\emph{critical} if the derivative of the period along a transversal vanishes there, and
\emph{nondegenerate critical} if the second derivative is then nonzero.

\begin{theorem}\label{thm:center}
Suppose that the equation
\[
 \frac{du}{dt}=A(t)u^3+B(t)u^2,\qquad 0\le t\le1,
 \qquad \deg A,\deg B\le d,
\]
where $A,B$ are real polynomials, has $N\ge2$ positive hyperbolic closed solutions, that is,
solutions with $u(0)=u(1)$ at which the derivative of the map $u(0)\mapsto u(1)$ differs from
one. Then there is a polynomial vector field in the plane, of degree at most $3d+19$ and
reversed by the reflection $(x,y)\mapsto(x,-y)$, that has a global center, at least $N$ periodic
orbits of one common period and at least $N-1$ nondegenerate critical orbits.

Moreover, for some absolute $c>0$ and every sufficiently large $D$, a polynomial
field of degree at most $D$ has more than $D^{c\sqrt{\log\log D}}$ nondegenerate critical
orbits about a single global center.
\end{theorem}

Theorem~\ref{thm:surfaces} is proved in Section~\ref{sec:surface-dichotomy},
Theorem~\ref{thm:separating} in Section~\ref{sec:separating} and Theorem~\ref{thm:smooth}
in Section~\ref{sec:smooth}. Sections~\ref{sec:triglower} to~\ref{sec:criticalperiods} contain the
proofs of Theorems~\ref{thm:abel} to~\ref{thm:center}. Appendix~\ref{sec:polygon} compares
finite lists of rational scalar equations, whose coefficients may jump, with planar
polynomial fields of an explicit degree.

\subsection{Methods and relation to earlier work}

\emph{Surfaces.} The bound on the sphere is Corollary~1.1 of \cite{Sphere}. For the other
surfaces we construct an analytic family on the torus with a free orientation-reversing
symmetry. It descends to the Klein bottle, and coverings and blow-ups carry it to all
remaining closed surfaces. For Theorem~\ref{thm:separating} the key is that an oriented
transverse arc meets a separating orbit at most once. This crossing argument is used on
the sphere in \cite[Theorem~6.4]{Sphere} and, for generic smooth families, in \cite{Gul}.
It reduces the return germ to a bounded number of scalar transitions, and the joint
definability theorem \cite[Theorem~B]{Sphere} then bounds both the count and the orders of
the zeros. Theorem~\ref{thm:smooth} uses the conjugacy theorem of Yoccoz \cite{Yoc}. It
concerns the space of all smooth families and says nothing about generic analytic ones.
The statements on the sphere and the projective plane and Theorem~\ref{thm:separating}
depend on \cite{Sphere}. The constructions on the other surfaces do not.

\emph{Growth.} Superpolynomial growth of the number of limit cycles of planar polynomial
systems is due to Gerko \cite{Gerko}, and Lu \cite{Lu} proved it for Abel equations with
polynomial coefficients on an interval. We use the pairs of compositions of \cite{Lu} and adapt their
realization to the circle, where the coefficients must agree to every order at the cut.
The new ingredient is the periodic function \eqref{eq:triglower-profile}. Theorems~\ref{thm:abel}
and~\ref{thm:center} and Corollary~\ref{cor:rigid} depend on \cite{Gerko} and \cite{Lu}. For trigonometric
coefficients of degree one the Abel equation \eqref{eq:triglower-abel} is settled in \cite{YHL}.
Finiteness for fixed degrees is known: for scalar equations it follows from
\cite[Theorem~B]{Sphere} by composing solution maps, and for planar fields from \cite{OAI}.
Theorem~\ref{thm:thin} adds a comparison of the two counts in an explicit degree.
Theorem~\ref{thm:center} starts from Lu's polynomial equation and makes its endpoint
displacement visible in the period. Rigid systems cannot serve here,
since all their periodic orbits have the same period $2\pi$. The theorem gives a lower
bound only. For Hamiltonian examples see \cite{Cen}; our global centers need not be
Hamiltonian.

During the preparation and submission of this manuscript, we learned that Kozlovski
\cite{Koz} had already found unbounded numbers of attracting cycles in analytic families
on the torus. Our construction reaches beyond the torus: with the known bound on the sphere it
settles every closed surface, and on the Klein bottle it gives the exact number of periodic
orbits.
Specifically, Kozlovski proves that for a Baire generic function $f$, in $C^k$ with $k\ge2$
or in the space of real analytic functions on a fixed strip, the circle maps $x\mapsto x+2\pi r+af(x)$ with small $a$ have arbitrarily many
attracting periodic trajectories \cite[Theorem~A]{Koz}. The same paper states this for
perturbations of constant vector fields on the torus, derives the resonance condition and
sketches the changes in the proof \cite[Sections~2.6 and~8]{Koz}. This holds for a
Baire generic choice of the perturbing field, and in this respect it is stronger than the
single torus example in Theorem~\ref{thm:surfaces}.
Our family is explicit and has exact counts, its symmetry makes the resonance survive on
the Klein bottle, and coverings and blow-ups carry it to the other closed surfaces.
Kozlovski also observes, without a written proof, that a generic nontrivial family of
circle diffeomorphisms has infinite cyclicity \cite[p.~2]{Koz}. Theorem~\ref{thm:smooth}
proves a quantitative form of this for smooth families of vector fields on the torus.

\section{Uniform finiteness on closed surfaces}
\label{sec:surface-dichotomy}

This section proves Theorem~\ref{thm:surfaces}.

\subsection{The sphere and the projective plane}
For the sphere we use \cite[Corollary~1.1]{Sphere}. By \cite[Section~10.1]{Sphere}
it also holds for a compact set of parameters in a real analytic manifold. Every family on the
projective plane lifts analytically to the sphere. An isolated
periodic orbit downstairs lifts to one or two periodic orbits,
each isolated: an isolating neighbourhood pulls back to a
neighbourhood containing no whole periodic orbits other than the lifts
of the given orbit, and if there are two lifts, they are disjoint compact
sets, so smaller neighbourhoods separate them.
Taking the bound upstairs suffices.

\subsection{A family on the Klein bottle}
We construct a torus family with a free orientation-reversing
symmetry, so that the obstruction of Kozlovski \cite[Sections~2.6 and~8]{Koz}
on the torus survives on the Klein bottle. In the limit an angular variable
moves once forwards and once backwards in each turn, and the two contributions
to the first variation add.

Use coordinates $(t,x)$ modulo $2\pi$ on the torus, with involution
$J(t,x)=(t+\pi,-x)$. Fix $0<c<1$ and choose strictly increasing
odd primes $q_j>j$, $j\ge1$. Set $m_j=j q_j$, $b_j=e^{-m_j^2}$ and
\[
 F(x)=\sum_{j\ge1} b_j\sin(m_j x),\qquad
 K(y)=\frac{1}{1+c^2-2c\cos y}.
\]
The series is locally normally convergent on the complex plane, so
$F$ is real analytic, odd and periodic.

For real parameters $\epsilon,a$ set $\rho=\epsilon a$ and define
\begin{align*}
 D&=\rho^2+\sin^2 t,\\
 M&=(1+c^2)D-2c\big((\rho^2-\sin^2 t)\cos x+
                              2\rho\sin t\sin x\big).
\end{align*}
Take the family
\begin{equation}\label{eq:klein-family}
 \dot t=D M,\qquad
 \dot x=2a\cos t\, M + 2a\rho D F(x).
\end{equation}
Both $D$ and $M$ are invariant under $J$. The second velocity
changes sign, as required for the field to descend to the Klein
bottle. These formulas are analytic through both parameter axes.
Taking $\epsilon$ and $a$ to be the sines of two independent angles
gives a compact analytic parameter torus.

For $\epsilon,a>0$ put $\theta(t)=2\arctan(\sin t/\rho)$.
Then $M=D/K(x-\theta)$, so $\dot t>0$.
Fix $n$ and set $N=q_n+1$, $\epsilon=1/N$.
With $z=x-N\theta(t)$ and $t$ as independent variable, division in
\eqref{eq:klein-family} and $\theta'=2\rho\cos t/D$ give
\begin{equation}\label{eq:klein-angular}
 \frac{dz}{dt}=a\,\frac{2\rho}{D}\,H(z,\theta(t)),\qquad
 H(z,u)=F(z+Nu)K(z+(N-1)u).
\end{equation}
The coordinate $z$ agrees with $x$ on $t=0,\pi,2\pi$.

Let $P_a$ be the lift of the full return on $t=0$ obtained by solving
\eqref{eq:klein-angular} on the real line. We claim
\begin{equation}\label{eq:klein-limit}
 \frac{P_a(z)-z}{a}\longrightarrow
       2\int_{-\pi}^{\pi} H(z,u)\,du
 \quad\text{in }C^1\text{ on the circle as }a\downarrow0.
\end{equation}
Indeed, the positive weight $2\rho/D$ has mass bounded by $4\pi$ per
turn. On the half-turn $-\pi/2<t<\pi/2$ the substitution
$s=\tan t/\rho$ gives
\[
 \frac{2\rho}{D}\,dt=\frac{2\,ds}{1+(1+\rho^2)s^2},\qquad
 \theta=2\arctan\left(\frac{s}{\sqrt{1+\rho^2s^2}}\right).
\]
On the translated half-turn the weight is unchanged and the angle
changes sign. The solution starting at $z$ stays within $O(a)$
of $z$ by the mass bound. Its derivative in the initial value
is $1+O(a)$ by the variational equation. Since $H$ and its first
two $z$-derivatives are bounded, the normalized displacement differs
in $C^1$ by $O(a)$ from the integral of $(2\rho/D)H(z,\theta(t))$
with $z$ frozen. This integrand is periodic in $t$.
Integrate over the two half-turns just described and let
$\rho=a/N\to0$. Dominated convergence with majorant $C/(1+s^2)$
and $u=2\arctan s$ gives \eqref{eq:klein-limit}. The convergence is
uniform in $z$, also for the $z$-derivative, since $H$ and its
$z$-derivative are uniformly continuous.

Use the absolutely convergent expansion
\[
 K(y)=\frac{1}{1-c^2}\sum_{\ell\in\mathbb Z} c^{|\ell|}e^{i\ell y}.
\]
A term from the positive frequency $m_j$ of $F$ survives integration
only if $m_j N+\ell(N-1)=0$. Since $N-1=q_n$ is coprime to $N$, this
means that $q_n$ divides $m_j$ and $\ell=-Nm_j/q_n$. The smallest contributing index is $j=n$,
since $j<n$ implies $j<q_n$ and $q_j\ne q_n$.
Including conjugate terms, the right side of \eqref{eq:klein-limit} is
\[
 -\frac{4\pi b_n c^{nN}}{1-c^2}
 \big(\sin(nz)+E_n(z)\big),\qquad
 E_n(z)=\sum_{\substack{j>n\\q_n\mid m_j}}
 \frac{b_j}{b_n}c^{N(m_j/q_n-n)}\sin(m_j z/q_n).
\]
Since $m_n\ge3$ and $m_j$ increase strictly, the sum of the sup norm
of $E_n$ and the sup norm of $E_n'/n$ is at most
\[
 \sum_{r\ge1}(2+r)e^{-6r}<\tfrac14,
\]
by setting $r=m_j-m_n$.
On the arcs $|nz-k\pi|\le\pi/4$ the derivative of $\sin(nz)$
dominates the error derivative, and elsewhere $|\sin(nz)|$ dominates
the error itself. Hence there are exactly $2n$ simple zeros modulo $2\pi$.
For each fixed $n$ and all sufficiently small positive $a$ these
are therefore the exact number of zeros of $P_a(z)-z$ on the
circle. Indeed $C^1$ convergence gives monotonicity and a change of
sign near each simple zero, and uniform convergence excludes all
other zeros. The lift displacement has size less than $2\pi$.
Thus the return has precisely these fixed points, each hyperbolic
since the derivative is positive and differs from one. There are
no additional periodic points since an increasing circle map with
fixed points preserves the complementary intervals and moves their
interior points strictly in one direction.

For the quotient, the first return to the image of $t=0$ is the
half-turn followed by reflection of $x$. This is an orientation-reversing
circle diffeomorphism $R$ with $R^2=P_a$ modulo $2\pi$ by equivariance.
It has exactly two fixed points since the displacement of a decreasing
lift decreases strictly by $4\pi$ in one turn. The other $2n-2$
fixed points of $R^2$ form pairs. The resulting $n+1$ periodic
orbits are hyperbolic, since a multiplier of absolute value one would
give a unit multiplier for the full turn. Moreover each of the $n-1$
orbits coming from a pair separates the Klein bottle. Indeed, in the
suspension of $R$ the two complementary intervals of the pair on
the section are each preserved by $R$, since it reverses orientation
and interchanges the two ends. Their suspensions give the two components
of the complement. The two remaining orbits, which come from the fixed points
of $R$, are one-sided and do not separate: the section without such a fixed
point is one interval preserved by $R$, and its suspension is the connected
complement of the orbit. Hence exactly $n-1$ of the $n+1$ orbits separate
the Klein bottle. This also explains the role of orientability in
bounds for separating orbits.

\subsection{Passage to all higher genera}
For an orientable surface of genus $g\ge2$ take a connected two-sheeted
cover of the torus with simple branching over $2g-2$ distinct marked points.
For example, cut two copies along $g-1$ disjoint embedded intervals
with these ends and glue opposite banks between copies. The charts
$w\mapsto w^2$ over the ends, together with the unbranched charts,
give a compact Riemann surface and a holomorphic map $\Pi$ to the
complex torus. The Euler characteristic is $-(2g-2)$.
Choose analytic positive area forms $\omega$ upstairs and $\eta$
downstairs, available for example from real analytic embeddings.
Define $Y$ upstairs from the torus field $X$ by
\[
 \iota_Y\omega=\Pi^*(\iota_X\eta).
\]
This depends analytically on points and parameters even at the branch
points. Elsewhere $d\Pi(Y)=(\Pi^*\eta/\omega)X\circ\Pi$ with positive
factor. At a simple branch point and for nonsingular $X$ the linear
part of $Y$ is a nonzero complex multiple of $\bar w$ in the branching
coordinate, hence a hyperbolic saddle. Discard the at most $2g-2$
periodic orbits containing a branch
value. Each remaining orbit has a closed lift, covering it once or
twice. Its transverse multiplier is the corresponding power of the
original multiplier, since positive time changes preserve return maps.
Different downstairs orbits give distinct lifts. The inherited counts
are unbounded.

For the connected sum of $h\ge3$ projective planes, take the real
projective blow-up of a torus at $h-2$ distinct points. Each blow-up
replaces a disc by a M\"obius band. Before lifting, multiply the
torus field by the analytic function
\[
 B(t,x)=\prod_{(t_j,x_j)}(2-\cos(t-t_j)-\cos(x-x_j))
\]
over those points. It is positive elsewhere and vanishes to order
two at each point. In local coordinates $(u,v)=(s,sw)$ centered
at a point, the lifted components of $B(X_1,X_2)$ are
$BX_1$ and $B(X_2-wX_1)/s$ evaluated at $(s,sw)$.
The factor $B(s,sw)$ is divisible by $s^2$, giving an analytic
extension. Interchanging $u,v$ gives the other chart.
Deleting at most $h-2$ orbits leaves all the others unchanged up to
analytic conjugacy of their transverse maps.

These models cover all surface types by the classification of closed
surfaces. The real analytic structure is immaterial by uniqueness
of the compatible real analytic structure up to analytic diffeomorphism
(the Whitney approximation and Grauert embedding theorems).
This proves Theorem~\ref{thm:surfaces}.\hfill\qedsymbol

\section{Separating cycles and multiplicities}\label{sec:separating}
Let $S$ be a closed orientable analytic surface. The multiplicity
of an isolated periodic orbit is the vanishing order of the displacement
of its first return, the return map minus the identity, in a regular analytic
transverse coordinate. Analytic coordinate changes preserve this number. In a flow tube the nearby return
exists analytically, and its germ cannot be the identity at an isolated orbit.

\begin{proof}[Proof of Theorem~\ref{thm:separating}]
We use \cite[Theorem~B]{Sphere}, on scalar initial value problems. It places all solution graphs of a globally
subanalytic family of scalar equations $dy/dx=f(a,x,y)$ in one
o-minimal expansion of the real field with restricted analytic functions
and the exponential function, jointly in initial values and
parameters, on the maximal intervals of existence. The phase domains
must be open and the slopes $C^1$ in the phase variables.
We work in this expansion. The use of transverse arcs to cut an orbit
is the same geometric observation as for the sphere in
\cite[Theorem~6.4]{Sphere}.
On an orientable surface it applies to any separating periodic orbit.

\paragraph{A bounded number of pieces.}
Choose finitely many compact coordinate boxes with interiors covering
$S$, each inside a larger coordinate box with analytic extension across
its closure. Do the same on parameter space. The boxes, field components
and chart changes are globally subanalytic in these charts, by
compactness and local analyticity. Equivalently one can use an analytic
embedding of the compact manifold and restrict the charts to these
boxes. Assign each regular point to the first small box containing it
and to a component of the velocity maximal in absolute value there,
resolving ties by order. Record its sign. These are definable tests.

Use a cylindrical $C^1$ cell decomposition with parameters first, refining
these tests and the singular locus, in surface charts. More explicitly,
one can partition the surface by the first box containing each point,
then decompose those sets in their respective coordinates.
This gives a uniformly bounded number of open planar cells, regular arcs
and points in each fiber. Subdivide each regular arc further by the sign
of the determinant of its tangent and the field in its chart, including
zero as a separate case. This requires only boundedly many further pieces
by definability and uniform finiteness. Ignore singular cells.

A separating orbit is a simple closed curve with a consistent choice of
side, using the surface orientation and the field direction. Along any
one oriented transverse arc successive intersections would alternate
in crossing direction. All crossings have the same direction, so there
is at most one. On a tangent arc, uniqueness implies that the full
open arc belongs to a single trajectory. If that trajectory is the
periodic orbit, the arc therefore occupies one connected interval of
the orbit circle. Each point cell contributes at most one point.
Removing these intersections leaves only boundedly many intervals,
each in one open cell. The entire orbit cannot lie in one open cell
because the chosen coordinate is strictly monotone. We obtain at most
$L$ closed pieces per orbit by including the ends of the intervals and
of the tangent arcs. A cut can also be made at any one specified point,
increasing $L$ by one. Each piece remains in the assigned larger chart
and its chosen component is nonzero even at its ends: it dominates the
other component by continuity and the field is nonzero there.

\paragraph{Counting the orbits.}
Each such piece is a graph of a scalar solution after ordering the two
coordinates and possibly reversing the first. Its slope is the quotient
of the two velocity components on the open set where the denominator
has the prescribed strict sign in the larger box. This meets the
hypotheses above. A finite list of pieces can thus be parametrized
definably by endpoints, chart choices and field parameters. Require
that the end of each graph be the start of the next, cyclically, that
each have positive extent in the direction of travel and that there
be no repetitions except for the joins and closure. All tests are
definable. Every such list gives a genuine periodic orbit: the velocity
in the chosen independent coordinate is bounded away from zero on each
compact piece, and uniqueness joins the pieces. Conversely the family
of lists of length at most $L$ contains every separating periodic orbit.

Retain only lists whose image separates $S$. This is a definable test
by definable triviality of the family of complements.
Take one point per image by lexicographic minimum in fixed Euclidean
embedding coordinates. This gives a definable family of sets of
representatives. A separating limit cycle gives an isolated representative.
Indeed, choose a narrow annulus with positive angular velocity along a
turn about that orbit, and a small transversal with increasing return map
having no other fixed point. The two statements here are in smooth
tubular coordinates, with angle increasing along the orbit.
For starts in a sufficiently small transverse interval one full turn
stays in the annulus. A separating periodic orbit hits the connected
short transversal at most once by the crossing argument above.
Suppose that other retained representatives accumulated at the given point.
In a flow box they slide along their orbits to points of the short
transversal that are near the given orbit. The one-turn endpoint of such a
start, when it is near enough, lies on that same transversal, so it is the
start itself, a second fixed point of the return map. This is a contradiction.
Thus among the retained representatives the given point is isolated. O-minimal uniform finiteness applied to the isolated points
bounds their number.

\paragraph{Counting orders.}
At each join choose a short analytic transverse segment through the join,
for instance a coordinate level transverse in one of the two charts.
For a full orbit cut as above, the transitions near the given pieces
are members of a definable family of one-variable maps. We avoid
a definable choice of analytic germs as follows. In the chosen
graph chart, allow the starting point to vary on the incoming section.
Follow its scalar graph up to an intersection with the outgoing section,
using only a small interval of the independent coordinate about the
original endpoint for that intersection. Both sections are expressed
by chart changes, on intervals chosen inside the open chart overlaps.
Transversality and the implicit function theorem
give existence, uniqueness and analyticity locally, after shrinking
the intervals. The intervals themselves are extra real parameters.
The formula for the unique intersection on that interval is definable,
and composition through at most $L$ sections gives a definable family
containing a representative of every needed return germ. Use the same
initial and final transverse coordinate. The resulting germ follows
exactly one circuit by construction and continuous dependence.

For each displacement $D$ in this family and each marked fixed point $z$,
consider the finite limits, when defined,
\[
 \lim_{h\downarrow0}\frac{hD'(z+h)}{D(z+h)}.
\]
This logarithmic derivative is used in \cite[Section~3.4]{Sphere} to detect
integer orders. For the analytic, nonidentity germs under consideration the
limit is the positive integer order. To use discreteness, we restrict the
family to genuine analytic maps. Require at each step a nonzero
denominator along the compact segment, a transverse hit strictly inside
both chosen open intervals, and uniqueness of that hit for starting
points in a neighborhood. These are definable conditions. The analytic
implicit function theorem gives the analytic germ for every tuple
passing these tests. Require also $D(z)=0$ and isolation. The set of
limits is now definable by the ordinary quantified definition of derivative
and limit and is contained in the positive integers. It is finite by
o-minimality. This bounds all orders and proves the assertion.
\end{proof}

On the projective plane the multiplicity of a limit cycle is defined in the
same way, by the first return map of a transversal.

\begin{corollary}\label{cor:multiplicity}
For every jointly real analytic family of vector fields on the sphere or on the
real projective plane over a compact real analytic parameter manifold there is a
constant that bounds, for each member, the sum of the multiplicities of all its
limit cycles.
\end{corollary}

\begin{proof}
On the sphere every periodic orbit separates. On the projective
plane a two-sided orbit lifts with degree one on each component, preserving
the order. For a one-sided orbit the return reverses orientation and the
displacement has order one. Thus the bound on the sphere, applied to the lifted
family, and the bound on the number of limit cycles in
Theorem~\ref{thm:surfaces} give a uniform sum bound there too.
\end{proof}

\section{Smooth families on the torus}\label{sec:smooth}

We make explicit the generic-circle-family observation in
\cite[p.~2]{Koz} and obtain a quantitative version in the full space of
smooth families of torus fields. The coordinates $t,x$ are taken
modulo one, the parameter is $\lambda\in[0,1]$, and we use the joint
$C^\infty$ topology. The set $\mathcal U$ of Theorem~\ref{thm:smooth}
is open by continuity of the rotation number, and it is not empty: take
$\dot t=1,\ \dot x=\lambda$.

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
Fix an open subinterval $J$ of $(0,1)$ with rational endpoints and a
threshold $Q\in\mathbb N$.
The set $\mathcal V_J$ of families in $\mathcal U$ whose lifted rotation number varies on $J$
is open. Within it the existence of the required cycles for some
$\lambda\in J$, $q>Q$, is open by hyperbolicity. To prove density,
pick a parameter in $J$ of Diophantine rotation number $\alpha$,
possible by continuity and density of quadratic irrationals.
By \cite[corollary in the introduction]{Yoc}, the return map at this
parameter is smoothly conjugate to $u\mapsto u+\alpha$.

In these fixed conjugacy coordinates replace the rotation by
\[
 u\longmapsto u+p/q+b\sin(2\pi q M_q u)
\]
for a sufficiently close reduced rational $p/q$ with $q>Q$,
then sufficiently small $b>0$. The replacement is as close as
desired in any prescribed finite number of derivatives. It permutes
the $2q M_q$ zeros of the sine as the rational rotation does.
Each orbit has length $q$, and at the points of each orbit the
derivatives are all $1+2\pi q M_q b$ or all $1-2\pi q M_q b$,
both positive. This gives the claimed counts.

For completeness, let $P$ and $\widetilde P$ be the original and
replacement maps back in the section coordinate, and put
$D=P^{-1}\circ\widetilde P$. For the chosen parameter use a lift of
$D$ close to the identity. On $0\le t\le1$ use the coordinates
$(t,y)$ given by following the original field from $(0,y)$, with
$t$ as time. Replace $dy/dt=0$ by the velocity of the isotopy
$D_t(y)=y+\chi(t)(D(y)-y)$, that is,
$\partial_t D_t\circ D_t^{-1}$. Here $\chi$ increases smoothly from
zero to one and is constant near the ends. This perturbation vanishes
near the seam. In the original coordinates keep $\dot t$ unchanged,
and extend the change in $\dot x$ by multiplying by a smooth function
of the parameter supported in $J$ and equal to one at the chosen
parameter. At that parameter the new return is $P\circ D$.
The coordinate change and cutoff are fixed before choosing the
approximation, so the perturbation is arbitrarily small in the family
topology. This proves density.

For each $J,Q$ take the union of this open dense subset of
$\mathcal V_J$ with the exterior in $\mathcal U$ of the closure of
$\mathcal V_J$. These are open dense sets in $\mathcal U$. Intersect
over the countably many pairs and use continuity to find a rational
subinterval with variation in any interval with variation.
\end{proof}

Taking $M_q=q$ already precludes a residual set of uniformly bounded
families on the torus. This concerns the space of all smooth families and makes no
genericity assertion for analytic families.

\section{Abel equations with a prescribed coefficient}
\label{sec:triglower}

\begin{proof}[Proof of Theorem~\ref{thm:abel}]
We use the following result of Lu \cite[Lemma~3.3 and equations (3.3)--(3.4)]{Lu},
whose proof uses \cite[Lemma~2.1 and Section~6]{Gerko}. Call a real polynomial
of positive even degree that is nonnegative on the real line a profile.
For either of the two kernels
\[
 K_1(z,h)=\frac1{z+h},\qquad
 K_2(z,h)=\sqrt{z+h^2}-h,\qquad z>0,\ h\ge0,
\]
use elementary maps given by the value at $+\infty$ of
\[
 \frac{dZ}{ds}=a K(Z,Q(s)),\qquad Z(-\infty)=z ,
\]
where $a>0$ and $Q$ is a nonnegative polynomial on the real line
of positive even degree. For every sufficiently large integer $n$
there are two finite compositions $F,G$ for the same kernel such
that $F-G$ has at least $2^n-1$ distinct simple positive zeros.
If $L$ is their total length and $m$ the largest profile degree, then
\begin{equation}\label{eq:triglower-cost}
 \log(Lm)=O(n/\sqrt{\log n}).
\end{equation}
The estimate with total length follows from Lu's estimate with maximum
length by a factor of at most two inside the logarithm.
The realization on the circle, where the coefficients must agree to every
order at the cut, adapts Lu's realization on an interval: the two shots, the
placement of the nodes, the interpolation and the convergence argument follow
\cite[Lemma~3.2]{Lu}, the multiplier is computed as in \cite[Section~3.4]{Lu}, and
the final adjustment of $P$ is that of the proof of \cite[Theorem~1.3]{Lu}. The
interpolating weights go back to \cite[Section~7.2]{Gerko}. New here is the periodic
function \eqref{eq:triglower-profile}, including the product that suppresses
contributions at the antipodal points.

Choose times $b<e<b+2\pi$ with an open arc of $g<0$ in $(b,e)$
and an open arc of $g>0$ in $(e,b+2\pi)$.
Shoot from $b$ forwards to $e$ and from $b+2\pi$ backwards to $e$.
Place one distinct node $t_i$ per elementary map in the appropriate
open arc in traversal order, using $F$ on the first shot and $G$
on the second. Write $a_i,Q_i$ for its data,
$\epsilon_i=-\operatorname{sgn}g(t_i)$ for its direction, and
$w_i=a_i/|g(t_i)|$.
For $N>1$ put $D_i(t)=1-\cos(t-t_i)$ and set
\begin{align}
 H_N(t)={}&N^{-2}+N^2\prod_{j=1}^L D_j(t)^2 \notag\\
 &+\sum_{i=1}^L Q_i\left(\frac{\epsilon_i N\sin(t-t_i)}{w_i}\right)
 \prod_{j\ne i}\left(\frac{D_j(t)}{D_j(t_i)}\right)^{m/2+1}.
 \label{eq:triglower-profile}
\end{align}
This is positive and belongs to $\mathcal T_{Lm}$ since
$2L\le Lm$ and $m+(L-1)(m/2+1)\le Lm$.
The product in the first line prevents additional contributions at
the antipodal zeros of the sine factors.

For $K=K_1$ or $K_2$ consider
\begin{equation}\label{eq:triglower-scaled}
 Z'=-Ng(t)K(Z,H_N(t)).
\end{equation}
The changes of state and coefficients realizing this equation are
\[
\begin{array}{c|c|c|c}
 K & x & A & B \\ \hline
 K_1 & \sqrt N/(Z+H_N) & g & -H_N'/\sqrt N \\[2pt]
 K_2 & N/(2\sqrt{Z+H_N^2}) & -P(P'+g),\quad P=2H_N/N & g
\end{array}
\]
as follows by differentiating $v=1/x$ and using $v'=-B-A/v$.
Both coordinates have nonzero $Z$-derivative and are periodic in time.
The varying coefficient has degree at most $2Lm+\deg g$.

We verify convergence of the two shooting maps of
\eqref{eq:triglower-scaled} in $C^1$ on compact positive input intervals.
In a small fixed neighborhood of a node use
$t=t_i+\epsilon_i w_i s/N$ so that $s$ increases along the shot.
For bounded $s$ the first line of \eqref{eq:triglower-profile} is
$O(N^{-2})$, and the $i$-th summand tends to $Q_i(s)$.
Each other summand is $O(N^m N^{-m-2})$ by the vanishing factor at $t_i$.
Hence the equation in $s$ tends to the prescribed elementary equation,
including the first derivative of the field in $Z$.

Choose disjoint node neighborhoods sufficiently small that each
$i$-th weight is bounded below there by a positive constant and
$|\sin(t-t_i)|\ge |t-t_i|/2$. Positivity of the leading coefficient
and the degree bound $\deg Q_i\ge2$ give
\[
  (1+H_N(t))^{-1}\le C_i/(1+s^2)
\]
on the entire rescaled neighborhood.
Outside all neighborhoods $H_N\ge C N^2$ for a fixed $C>0$.
On compact positive $Z$-intervals both kernels and their first two
$Z$-derivatives are bounded by a constant times $(1+h)^{-1}$, using
$K_2=Z/(\sqrt{Z+h^2}+h)$.
Thus, extending each rescaled field by zero outside its rescaled
neighborhood, dominated convergence gives convergence in the integral
of the uniform $C^1$ norm in $Z$. On the remaining arcs the corresponding
integral in $t$ is $O(N^{-1})$.
The finitely many limiting motions from the compact input interval
stay in a compact subset of $(0,\infty)$ since the motions increase
and the terminal values are finite. Enlarge this subset to a compact
interval with a positive margin. Gronwall's inequality up to first
exit on each successive piece excludes exit for $N$ sufficiently large.
Applying the variational equation and the integrable second-derivative
bounds gives convergence of the input derivatives as well.

Let $F_N,G_N$ denote these shooting maps. Around the selected simple
zeros take disjoint compact intervals on which $F-G$ changes sign and
its derivative stays away from zero. For large $N$ each contains a
simple zero of $F_N-G_N$. At a match the local full return in $Z$ is
$G_N^{-1}\circ F_N$ with multiplier $F_N'/G_N'\ne1$.
The coordinate changes preserve the multiplier and give distinct
positive periodic solutions.

For the second kernel $1/P$ is itself a solution and lies strictly above
the selected graphs since $Z>0$. Its multiplier in $v$ is
$\exp(-\int_b^{b+2\pi}g/P\,dt)$ by the formula for $A$.
If necessary change $P$ to $P+\delta g$ and change $A$ accordingly.
The integral has strictly negative derivative at $\delta=0$,
equal to $-\int_b^{b+2\pi}g^2/P^2\,dt$.
A sufficiently small change preserves the selected hyperbolic
solutions and their strict ordering by compactness.
The resulting degree is at most $2\max\{Lm,\deg g\}$.
For the first kernel the mean of $B$ vanishes by periodicity.

Finally choose $n=\lfloor c_0\log d\sqrt{\log\log d}\rfloor$
for a sufficiently small absolute $c_0>0$.
By \eqref{eq:triglower-cost} and $\log n\sim\log\log d$ we can
ensure $Lm\le d^{1/2}$. For large $d$ the degree budget holds
and $2^n-1>d^{c\sqrt{\log\log d}}$ for any fixed
$0<c<c_0\log 2$.
\end{proof}

\begin{remark}
The condition that $g$ takes both signs is needed.
If $g$ is not identically zero and has one weak sign, there is at most one nonzero
periodic solution in either family. This is the periodic form of
\cite[Proposition~3.1]{Lu}; see also the uniqueness criterion of \'Alvarez, Gasull and
Giacomini \cite{AGG}, recalled in \cite[pp.~2--3]{YHL}. Indeed on a branch $\sigma=\operatorname{sgn}x$
use $v=1/x$ when $A=g$. Integrating $v'=-B-g/v$ determines the only
possible sign of $v$, and the multiplier is $\exp(\int g/v^2)$.
When $B=g$, put $u=v^2$. Integrating $u'=-2A-2\sigma g\sqrt u$
determines the sign $\sigma$, and the multiplier is
$\exp(-\sigma\int g/\sqrt u)$.
All integrals are over one turn. On the allowed branch the finite
return domain between any two periodic graphs is filled by intermediate
solutions by ordering. All zeros of its displacement would be simple
with derivatives of the same sign, so there can be at most one.
For $d\ge\deg g$ the choice of the variable coefficient as $-g$ attains one
with $x=1$. If $g$ vanishes identically the equation is separable and has no isolated
nonzero periodic solutions.
\end{remark}

\section{Comparison with rigid systems}\label{sec:annulus}

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
We recall the sign argument of \cite[Lemma~2.1]{Lu}; for the refinement to simple
zeros compare \cite[Lemma~11.8]{OAI}.
The final-minus-initial displacement for $u'=f(t,u)+\lambda$
is analytic near each selected initial value at $\lambda=0$.
Its derivative in $\lambda$ is strictly positive there by variation
of constants. Take disjoint small intervals around the isolated zeros
with nonzero endpoint displacements. A crossing persists for both
signs of small $\lambda$. At a noncrossing zero, one of the signs
produces two crossings, one to either side of the old zero.
The better of the two choices thus produces at least $N$ roots.
They can be taken simple: locally the zero set is a nonconstant
analytic graph of $\lambda$ over the initial value, with no critical
point sufficiently close to but different from the old zero.
Absorb this fixed small shift into $a_0$.

Choose polynomials $A_j(X,Y)$ of degree at most $d$ with
$A_j(\cos t,\sin t)=a_j(t)$, using real and imaginary parts of
$(X+iY)^k$. For $\varepsilon>0$ set
\[
 s=\frac{X^2+Y^2-1}{\varepsilon},\qquad
 R(X,Y)=\frac{\varepsilon}{2}\sum_{j=0}^n A_j(X,Y)s^j.
\]
The field \eqref{eq:rigid} has degree at most $d+2n+1$.
The coordinate $s$ on a thin annulus and the approximation of the return map are
those of \cite[Section~5.5]{Gerko}.
Using the angle $t$ as time gives
\[
 \frac{ds}{dt}=(1+\varepsilon s)
    \sum_{j=0}^n A_j\big(\sqrt{1+\varepsilon s}\cos t,
                         \sqrt{1+\varepsilon s}\sin t\big)s^j.
\]
On a fixed compact interval containing the selected perturbed graphs
in its interior this is a smooth perturbation of \eqref{eq:scalar}
as $\varepsilon\to0$. The time-$2\pi$ maps converge in $C^1$
on small neighborhoods of the selected initial values by continuous
dependence for the equation and its first variation.
The simple fixed points persist. Each resulting orbit is a polar graph
and makes exactly one turn in $2\pi$, so this is its minimal period.
Uniqueness orders the graphs strictly at each angle.
Their radii tend uniformly to one, proving the assertion.
\end{proof}

By the uniform theorem of \cite[Theorem~1.1]{OAI}, in the formulation
of \cite[Theorem~A]{Exposition}, the comparison gives a finite bound.
It supplies no effective estimate for the planar Hilbert number.
Conversely, Theorem~\ref{thm:thin} transfers lower bounds.

\begin{proof}[Proof of Corollary~\ref{cor:rigid}]
Apply Theorem~\ref{thm:thin} with $n=3$ and $d=D-7$ to the examples of
Theorem~\ref{thm:abel}, for one fixed $g$, and decrease the absolute constant
$c>0$. In this application the initial solutions are already
hyperbolic and no shift is necessary.
\end{proof}

\section{Oscillation of the period at a global center}
\label{sec:criticalperiods}

\begin{proof}[Proof of Theorem~\ref{thm:center}]
The second statement follows from the first and from \cite[Theorem~1.3]{Lu}:
for $A(t)=t-1/2$ and every large $d$ there is a polynomial $B$ of degree at most $d$
for which the equation has more than $d^{c\sqrt{\log\log d}}$ positive hyperbolic
closed solutions. Take $d=\lfloor(D-19)/3\rfloor$.
A reduction of the constant in the exponent absorbs the linear
degree change and the loss of one orbit.

For the first statement, write $E(r)$ for the final value of the scalar solution starting at $r$.
On a compact interval $I$ of positive initial values containing the $N$
chosen fixed points in its interior, all the solutions exist and are
positive. This follows by continuation near the extreme fixed points
and order preservation between them. Choose $I$ with a slightly larger
interval having the same properties. The map $E$ is analytic there
and $E'>0$ by the variational equation.

For small real $\tau$ put
\[
 L_\tau(r)=(1-\tau)r-(1+\tau)E(r).
\]
At $\tau=0$ the chosen zeros are simple. They persist in the interior
of $I$. Choose $\tau$ arbitrarily close to zero so that
$(1-\tau)/(1+\tau)$ is a regular value of $E'$ on the larger interval,
by Sard's theorem. Thus $L_\tau$ has at least $N$ simple zeros and,
by Rolle's theorem, at least $N-1$ nondegenerate critical points in
the interior of $I$. Fix this $\tau$.

\paragraph{Encoding the equation.}
Set $t(x)=(1+x^3)/2$ and
\[
 \begin{aligned}
 f(x,u)&=\tfrac32 x^2\bigl(A(t(x))u^3+B(t(x))u^2\bigr),\\
 m&=\lceil(3d+1)/2\rceil,\qquad
 P(x,u)=1+\delta(1+x^2)^m(1+u^2)^2,\\
 u&=(x^2+y^2-1)/\varepsilon,\qquad S(v)=1+v+v^2 .
 \end{aligned}
\]
Use positive $\kappa,\delta,\varepsilon,\rho$, chosen small in that order.
With $u$ evaluated as above, take the polynomial field
\begin{equation}\label{eq:periodfield}
 (\dot x,\dot y)=(\rho^2+y^2)\,S\bigl(\kappa(x+\tau)u\bigr)
 \left(yP,\,-xP+\tfrac{\varepsilon}{2}f\right).
\end{equation}
Its degree is at most $8+\max\{2m+9,3d+8\}\le3d+19$.
For fixed $\delta>0$ one has $|f/P|\le C_\delta |x|$ on the
whole $(x,u)$-plane, since $2m\ge3d+1$ and $f$ contains $x^2$.
After dividing the field by the positive factors and by $P$, its
components are therefore $y$ and $-a(x,y)x$, with
$1/2\le a\le3/2$ for small $\varepsilon$. This normalized field has
at most linear growth, and off the origin the clockwise angular speed
lies between $1/2$ and $3/2$. Reflection in the $x$-axis reverses time.
Each arc between successive axis hits closes by reflection, and every
point off the origin lies on such an orbit. The original positive
speed factors preserve these compact periodic images. One full turn
is the least return, and the origin is a global center.

\paragraph{The two ends of the upper arc.}
Where $y>0$, direct division gives
\[
 \frac{du}{dx}=\frac{f(x,u)}{P(x,u)}.
\]
Write $U_\delta(x,r)$ for its solution with $U_\delta(-1,r)=r$.
For $\delta=0$ it is the original solution evaluated at $t(x)$.
Consequently $U_0(1,r)=E(r)$. For all sufficiently small $\delta\ge0$
the functions $U_\delta$ are positive and smooth in all arguments
on a common neighborhood of $[-1,1]\times I$ in $(x,r)$, by compactness
and smooth dependence. The upper arc
\[
 y=\sqrt{1-x^2+\varepsilon U_\delta(x,r)}
\]
meets the axis at simple roots $x_-(r)$ and $x_+(r)$ of the radicand
near $-1$ and $1$, respectively. Between them it stays positive by
uniform convergence on compact interior intervals and monotonicity
near the ends. These roots tend smoothly to $-1,1$ as
$\varepsilon\to0$. The points $(-1,\sqrt{\varepsilon r})$
form a transversal, one hit per orbit on this upper arc.

\paragraph{Reading the two values from the period.}
Let $T(r)$ denote the period in \eqref{eq:periodfield}.
Write $u_\pm=U_\delta(x_\pm,r)$ and
$Q(x,u)=-xP(x,u)+\varepsilon f(x,u)/2$.
For fixed $\kappa,\delta,\varepsilon$ as above,
\begin{equation}\label{eq:periodread}
 \frac{\rho T(r)}{\pi}
 \ \longrightarrow\
 \sum_{\sigma\in\{-,+\}}
 \frac{1}{S(\kappa(x_\sigma+\tau)u_\sigma)
                 |Q(x_\sigma,u_\sigma)|}
 \qquad(\rho\downarrow0)
\end{equation}
in $C^2(I)$. Indeed near each axis hit the orbit is a smooth graph
$x=x(y,r)$ for $|y|\le h$ with one common $h>0$, as $Q$ is bounded
away from zero there. The scaled time on this piece is the integral of
\[
 \frac{\rho}{\pi(\rho^2+y^2)}
 \frac{1}{S(\kappa(x+\tau)u)|Q(x,u)|}\,dy
\]
from $-h$ to $h$. The first factor is an approximate identity at zero.
It acts uniformly on the second factor and on its first two $r$
derivatives by compactness and continuity. On the two remaining arcs
one can integrate in $x$ with smooth moving ends, with $|y|$ bounded
away from zero. The scaled integrals and their first two derivatives
are $O(\rho)$. This proves \eqref{eq:periodread}.

Now let $\varepsilon\downarrow0$ and then $\delta\downarrow0$ on
the right of \eqref{eq:periodread}. Smooth dependence gives the
$C^2(I)$ limit
\[
 \frac{1}{S(\kappa(-1+\tau)r)}
 +\frac{1}{S(\kappa(1+\tau)E(r))}
 =2+\kappa L_\tau(r)+O_{C^2(I)}(\kappa^2).
\]
Thus $(\rho T/\pi-2)/\kappa$ can be made arbitrarily close to
$L_\tau$ in $C^2(I)$ by the stated successive choices.
The simple zeros and nondegenerate critical points persist on
disjoint small intervals. The zeros give regular orbits of least
period $2\pi/\rho$ and the critical points give the asserted
nondegenerate critical orbits.
\end{proof}

\appendix
\section{Closing a finite list of scalar equations around a polygon}
\label{sec:polygon}

Let $H_{\rm pl}(m)$ denote the supremum of the numbers of geometrically
distinct limit cycles of real planar polynomial fields of degree at most $m$.
It is finite by \cite[Theorem~1.1]{OAI}. This appendix extends the comparison of
Theorem~\ref{thm:thin} to coefficients that are rational and may jump, at the price of
a planar field that is not rigid.
Consider successive scalar equations
\begin{equation}\label{eq:polylegs}
  \frac{du}{ds}=\frac{P_i(s,u)}{B_i(s,u)},\qquad
  0\leq s\leq 1,\qquad i=1,\ldots,k ,
\end{equation}
with polynomials $P_i,B_i\in\mathbb R[s,u]$.
The final value on each interval is the initial value on the next.
A closed solution has the same final and initial values over the entire
list. We require finite values and nonzero denominators on each closed
interval, including both one-sided tests at a join. We count isolated
fixed points of this composition, once each. Pad by zero equations if
necessary so that $k\geq3$.

Write $w(Q)=\max\{\mu+k\nu:s^\mu u^\nu\text{ occurs in }Q\}$ with $w(0)=-\infty$,
where $k\ge3$ is the number of equations after padding.

\begin{proposition}\label{prop:polygon}
Suppose that $w(P_i)\leq p$, $w(B_i)\leq b$, with $p,b\geq0$.
The number of isolated closed solutions is at most
\begin{equation}\label{eq:polybound}
 H_{\rm pl}\bigl(k-1+b+\max\{p,k-1+b\}\bigr).
\end{equation}
When the $B_i$ are positive throughout $[0,1]\times\mathbb R$ the
sharper bound
\begin{equation}\label{eq:polypositive}
 H_{\rm pl}\bigl(k-1+\max\{p,k-1+b\}\bigr)
\end{equation}
holds.
\end{proposition}

The proof is given after an example.

Thus the planar uniform finiteness theorem gives a uniform bound
even when the coefficients jump at the joins. The comparisons themselves
are independent of finiteness.

For example, consider a list of polynomial and trigonometric time
coefficients, of degree at most $d$, multiplying powers of $u$ through
degree $n$. For a polynomial piece, affine rescaling gives $B_i=1$.
For a trigonometric piece of length less than $2\pi$, measured in its
phase $t$, set $z=\tan((t-t_{\rm mid})/2)$ and rescale $z$ affinely to
$s\in[0,1]$. Each harmonic of order $j$ has denominator $(1+z^2)^j$
and numerator of degree at most $2j$. Including $dt/dz=2/(1+z^2)$
gives $B_i=(1+z^2)^{d+1}$ and numerator of time degree at most $2d$.
Split a full period into two pieces. With $k$ counting all pieces after
splitting and padding, \eqref{eq:polypositive} applies with
$p=2d+kn$ and $b=2d+2$.

We now prove Proposition~\ref{prop:polygon}.

\paragraph{Preserving an arbitrary finite count.}
Select $N$ isolated closed solutions. Around their initial values choose
disjoint small closed intervals in the domain of the return map, with
nonzero displacement at the endpoints and no other zeros.
The maps depend analytically on initial data near the selected paths.
In the last equation add a small constant $\lambda$ to the right hand
side, replacing $P_k$ by $P_k+\lambda B_k$. The derivative of the final
value with respect to $\lambda$ is strictly positive by the scalar
variation of constants formula. Work in small neighborhoods where
the solutions remain finite and all denominators remain nonzero.

Each sign-changing zero gives a sign change across its interval for
either sufficiently small sign of $\lambda$. At each remaining zero
one of the two signs forces two sign changes, one on each side of the old
zero. One common choice therefore gives at least $N$ sign changes
on intervals with disjoint interiors. We may also take all resulting
zeros there to be simple. Indeed the zero set near each old zero is a
graph $\lambda=\lambda(u_0)$ by strict positivity of the parameter
derivative. The graph is analytic and nonconstant by isolation, so
sufficiently close to the old point its derivative can vanish only at
that point. Shrink the intervals first and then choose the perturbation.
The new numerator weight is at most $\max\{p,b\}$, which leaves
both displayed bounds unchanged. Below $P_i$ denotes the perturbed list.

\paragraph{A scalar coordinate on a planar annulus.}
Order the sides of a regular polygon centered at the origin in the
direction of travel. Write $L_i$ for inward affine equations, positive
in the interior and equal to one at the center, and extend the
coordinate $s_i$ increasing from zero to one on each side affinely
over the plane. For a planar point $z$ put
\[
  H(z)=\prod_i L_i(z),\qquad W_i(z)=\prod_{j\ne i}L_j(z),\qquad
  u=\frac{H(z)-\delta}{\varepsilon}.
\]
Take $0<\delta<1$ and $\varepsilon>0$. Use $C_i=B_i$ in general
and $C_i=1$ in the positive case. With
all arguments of $P_i,B_i,C_i$ equal to $(s_i(z),u)$, form a scalar
$D$ and a one-form $\omega$,
\[
  D=\sum_i W_i C_i B_i,\qquad
  \omega=\sum_i W_i C_i P_i\,ds_i .
\]
Identify one-forms with their Euclidean coefficient vectors. Take
a quarter-turn $J$ so that $J\nabla H$ travels in the prescribed
direction, and use the polynomial vector field
\begin{equation}\label{eq:polyfield}
  \dot z=J\bigl(D\nabla H-\varepsilon\omega\bigr).
\end{equation}
Each substituted monomial has degree at most its weight. Since $W_i$
and $\nabla H$ have degree at most $k-1$, the degree is at most
the argument in \eqref{eq:polybound} or \eqref{eq:polypositive},
respectively. Wherever $D>0$ the field satisfies the exact identity
\[
 du=\alpha(z,u)\,dz,\qquad \alpha=\omega/D
\]
along trajectories, since $v\cdot Jv=0$ for every vector $v$.
Here $\alpha(z,u)\,dz$ means evaluation of the one-form on the
planar displacement. On the relative interior of side $i$ only $W_i$
survives, giving precisely $(P_i/B_i)\,ds_i$.

\paragraph{Convergence at the corners.}
In the polygon interior, $\log H=\sum_i\log L_i$ has negative definite
Hessian and its maximum at zero. Thus $H=\delta$ there is a smooth
convex oval meeting each ray once, transversely. Write $z_\delta(\theta)$
for this point, with angle oriented in the direction of travel and
starting on the ray to the first vertex. As $\delta$ decreases to zero,
these parametrizations converge uniformly to the polygon parametrization
$z_0$, and in $C^1$ away from vertex directions on compact subarcs.
Indeed the radii increase to the continuous polygon radius, and on an
open side the radial derivative of $H$ is nonzero. The angular
derivatives stay uniformly bounded. For small $\delta$ each convex body
contains a fixed disk of radius $a>0$ and lies in a disk of radius $R$.
At a boundary point of radius $r$ the supporting unit normal makes
scalar product at least $a/r$ with the radial unit vector, so
$|dr/d\theta|\leq R^2/a$.

For clarity, treat $u$ in $\alpha$ as an independent argument.
Use compact tubes around the finitely many selected perturbed solution
graphs, parameterized by polygon angle. On a tube over the interior of
side $i$ its denominator $B_i$ is bounded away from zero. Near a vertex
this holds for both incident denominators by the two endpoint tests,
after shrinking the tubes. For $z$ inside and sufficiently near the
polygon, divide both sums defining $\alpha$ by $\sum_j W_j$. The
normalized weights are nonnegative and sum to one. They concentrate
on the incident sides as $z$ approaches a boundary point, since they
are proportional to $1/L_i$. The normalized $D$ is therefore bounded
below by a positive constant throughout these tubes. This applies
also for $C_i=1$ since the incident denominators are then positive.
The coefficients of $\alpha$ and their first two $u$ derivatives are
uniformly bounded there.

First let the scalar equation on the oval be
\[
 u'(\theta)=\alpha(z_\delta(\theta),u)\,z_\delta'(\theta).
\]
The right hand side and its $u$ derivative converge in $L^1$ in angle,
uniformly in the tube fibers, to the equations on the polygon.
This follows by bounded convergence, since there are only finitely
many vertex directions. The limit follows \eqref{eq:polylegs} in
order, with the increasing side coordinates as time. The integral
equation and Gronwall's inequality give uniform convergence of the
solutions for nearby initial values, first up to any exit from the
tubes and hence throughout the turn by taking smaller initial
neighborhoods. Applying the same argument to the scalar variational
equation gives $C^1$ convergence of the return maps.

Finally fix $\delta$ sufficiently small. In coordinates $(\theta,u)$
the point in \eqref{eq:polyfield} is $z_{\delta+\varepsilon u}(\theta)$.
On the compact tubes $D$ is positive and the angular velocity stays
positive for sufficiently small $\varepsilon$, by transversality
at $\varepsilon=0$. The exact identity gives
\[
 \frac{du}{d\theta}=
 \frac{\alpha(z_h,u)\,\partial_\theta z_h}
      {1-\varepsilon\alpha(z_h,u)\,\partial_h z_h},
 \qquad h=\delta+\varepsilon u .
\]
This converges with its $u$ derivative uniformly to the oval equation
as $\varepsilon\to0$, by smoothness for fixed $\delta>0$. The return
maps again converge in $C^1$. The $N$ simple fixed points persist
through both approximations. They give distinct hyperbolic planar
cycles, since each closes after one angular turn and meets the chosen
ray once. This proves Proposition~\ref{prop:polygon} for every finite
selection.\hfill\qedsymbol

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{AGG} M.~J.~\'Alvarez, A.~Gasull and H.~Giacomini, \emph{A new uniqueness criterion for the number of periodic orbits of Abel equations}, J. Differential Equations \textbf{234} (2007), 161--176, \href{https://doi.org/10.1016/j.jde.2006.11.004}{doi:10.1016/j.jde.2006.11.004}.
\bibitem{Cen} X.~Cen, \emph{New lower bound for the number of critical periods for planar polynomial systems}, \href{https://arxiv.org/abs/2005.02195}{arXiv:2005.02195}.
\bibitem{Gerko} \emph{Superpolynomially many limit cycles in planar polynomial systems}, \href{https://hexagonmath.org/2612.06171v1}{Hexagon 2612.06171v1}, 2026. Listed contributor A.~Gerko.
\bibitem{Gul} A.~Gulkanov, \emph{The Hilbert--Arnold problem: uniform finiteness of limit cycles in generic families of smooth vector fields on the sphere}, \href{https://arxiv.org/abs/2612.11525v2}{arXiv:2612.11525v2}.
\bibitem{Koz} O.~Kozlovski, \emph{Cyclicity in families of circle maps}, Ergodic Theory Dynam. Systems \textbf{33} (2013), 1502--1518, \href{https://doi.org/10.1017/etds.2013.24}{doi:10.1017/etds.2013.24}. Page and section numbers refer to \href{https://arxiv.org/abs/1303.4245v1}{arXiv:1303.4245v1}.
\bibitem{Lu} H.~Lu, \emph{Bounds and growth for closed solutions of polynomial Abel equations}, \href{https://hexagonmath.org/2612.09712v1}{Hexagon 2612.09712v1}, 2026.
\bibitem{OAI} OpenAI, \emph{Uniform bounds for planar polynomial limit cycles}, \href{https://github.com/openai/math/tree/main/preprints/uniform-bounds-for-planar-polynomial-limit-cycles-September-24-2026}{September 24, 2026 preprint}.
\bibitem{Sphere} \emph{Global finiteness for analytic families on the sphere}, unsigned manuscript, December 22, 2026, \href{https://github.com/agerko1729/o-minimality/blob/5ae44f2cc372b63651a0ed3875a4c3e14d01d68d/papers/speissegger/speissegger-arxiv.pdf}{agerko1729/o-minimality, revision 5ae44f2cc372}.
\bibitem{Exposition} \emph{Uniform finiteness of limit cycles of planar polynomial vector fields}, \href{https://hexagonmath.org/2612.02523v1}{Hexagon 2612.02523v1}, 2026.
\bibitem{Yoc} J.-C.~Yoccoz, \emph{Conjugaison diff\'erentiable des diff\'eomorphismes du cercle dont le nombre de rotation v\'erifie une condition diophantienne}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{17} (1984), 333--359, \href{https://doi.org/10.24033/asens.1475}{doi:10.24033/asens.1475}.
\bibitem{YHL} X.~Yu, J.~Huang and C.~Liu, \emph{Maximum number of limit cycles for Abel equation having coefficients with linear trigonometric functions}, \href{https://arxiv.org/abs/2309.00510}{arXiv:2309.00510}.
\end{thebibliography}
\end{document}